\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=15.65cm,textheight=24.75cm,centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Nodal domain mergers and the spectrum near the ground state},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\title{Nodal domain mergers and the spectrum near the ground state}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
     \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
     \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\makeatother
\date{}

\newcommand{\vol}{\operatorname{vol}}
\newcommand{\cE}{\mathcal E}
\begin{document}
\begin{abstract}
Nodal domains of real eigenfunctions on a closed manifold can merge but cannot increase in number under smooth convergence to an eigenfunction nontrivial on each component. A moving domain merging \(r\) limiting domains has exactly \(r\) Dirichlet eigenvalues converging to the moving ground energy. At isolated conical zeros we give a sharp upper power for their gaps. Under regular polynomial blow-up all positive small gaps are individually asymptotic to the eigenvalues of a finite weighted graph, including when different necks have different scales.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}
The geometry of the zero set of a real eigenfunction influences the topology and spectrum of its nodal domains. For smooth elliptic equations, the work of Hardt and Simon \cite{HS} describes the regular nodal hypersurface and its lower-dimensional singular part. Under perturbation, the regular part can be tracked locally, but changes of connectivity at the singular set can alter the domain count. Maji, Mukherjee and Saha \cite{MMS} proved upper semicontinuity of the count on closed surfaces and gave a higher-dimensional reduction through chamber coarsening. Their Conjecture~6.4 proposes higher-dimensional upper semicontinuity under isolated conical singularities, uniqueness of the normalized blow-up and frequency pinching.

A second issue concerns the spectrum on the domains that have merged. Abatangelo, Felli and Terracini \cite{AFT} studied sharp spectral rates and splitting when a thin handle connects domains under nondegeneracy assumptions. Here the domains vary with an eigenfunction itself, so their ground energies are pinned to the same moving eigenvalue. We establish a labeling of the evolving nodal domains and identify their near-ground spectral clusters, then determine gap asymptotics when the local blow-ups are regular.

Let \(H_j=-\Delta_{g_j}+V_j\) be real smooth Schr\"odinger operators on a compact boundaryless \(n\)-manifold, \(n\ge3\), converging smoothly to \(H_0\). Suppose \(H_ju_j=\lambda_j u_j,\ \lambda_j\to\lambda_0\), with real eigenfunctions converging smoothly to \(u\), not identically zero on any component. A nodal domain is a connected component of the complement of the zero set. All domain Sobolev spaces below use the closure of interior smooth tests, with zero extension.
\begin{theorem}\label{first}
For large \(j\) there is a sign-preserving surjection from the old nodal domains \(D_i\) of \(u\) to the moving domains \(E_{j,a}\). Any fixed compact subset of \(D_i\) eventually lies in its assigned domain. For a moving domain formed from \(r\) old domains, exactly its first \(r\) Dirichlet eigenvalues approach \(\lambda_j\) and the next stays a positive distance above it.
\end{theorem}
The counting assertion of Theorem~\ref{first} resolves Conjecture~6.4 of \cite{MMS} for the full class of smoothly convergent eigenfunctions considered here: the uniform volume lower bound for nodal domains and exhaustion by compact cores replace the local assumptions at singularities. The spectral-cluster statement is an additional conclusion. Its proof is completed in Section~\ref{sec:mosco}, where we establish convergence of Dirichlet spaces under weaker \(L^p\) hypotheses. Section~\ref{sec:cones} gives an upper bound on the opening gaps at isolated conical zeros. Section~\ref{sec:graph} identifies the small spectrum by a weighted graph when the rescaled polynomials have regular zeros, with a separate analysis at each neck scale. Section~\ref{sec:sphere} proves sharpness on spheres and computes the leading coefficient in degree two.

Throughout we retain the dimension assumption \(n\ge3\) in keeping with the higher-dimensional conjecture. For the counting argument alone in dimension two, any fixed Sobolev exponent \(q>2\) replaces the critical exponent \(2n/(n-2)\) below, with volume power \(1/2-1/q\). This also gives a uniform positive volume bound. The later sections are stated for the original \(n\ge3\) range.

\noindent\emph{Proof of the counting and labeling assertions.} For a moving domain \(E\), the piece \(h=u_j\mathbf{1}_E\) belongs to \(H^1_0(E)\): truncate its signed magnitude below \(\varepsilon\), obtaining compact support in \(E\), and pass in \(H^1\). Its gradient is the restricted gradient, since Sobolev gradients vanish almost everywhere on level sets. Test the equation by \(h\); uniform form comparability gives \(\|\nabla h\|_2\le L\|h\|_2\) in a fixed metric. Sobolev and H\"older give \(\|h\|_2\le\vol(E)^{1/n}C_S(1+L)\|h\|_2\). Thus every domain occupies volume at least \(v_0=[C_S(1+L)]^{-n}\), also for the limiting operator. The old zero set is null: strong unique continuation gives finite vanishing order, and every order stratum is locally contained in the regular zero hypersurface of a derivative of one lower order (see also \cite{HS}).

Take connected compact cores in the finitely many old domains leaving total volume \(<v_0\); cover initially chosen compact sets by finitely many interior closed balls and join them with interior paths. Their signs persist. Every moving domain must meet a core, giving the surjection. Connecting any other specified compact subset to its core gives eventual inclusion; exhausting all old domains gives \(|E_{j,a}\triangle\bigcup_{i\mapsto a}D_i|\to0\), uniformly. On sufficiently small transverse balls, no internal domain can miss the nonzero boundary pieces, since it would be an entire domain of volume \(<v_0\). Take a radius with regular transverse limiting boundary intersections. Smooth convergence transports the boundary sign regions by a boundary diffeomorphism. For every pair of such regions in the same old local component, fix a nonzero sign path connecting interior points of the two regions, with short collars reaching the boundary; finitely many such paths and collars persist for large \(j\). Thus each old group of boundary regions stays connected in the moving ball. This proves the claimed coarsening also on transverse balls with regular, transverse limiting boundary intersections, as in \cite[Remark 6.5]{MMS}.
\section{Convergence of the Dirichlet spaces}\label{sec:mosco}
This version separates geometric assumptions from the operator whose spectrum will be compared. Let \(1<p<\infty\), let continuous \(u_j,u\in W^{1,p}\) converge in \(L^p\), with a null limiting zero set and finitely many old domains. Write \(h_{j,a}=u_j\mathbf{1}_{E_{j,a}}\) for its pieces (zero extended), which belong to \(W^{1,p}_0(E_{j,a})\) by the same magnitude truncation argument as above. Suppose \(\|\nabla h_{j,a}\|_p\le L\|h_{j,a}\|_p\) separately on each piece \(h_{j,a}\). Sobolev embedding into some \(L^q,\ q>p\), gives the analogue of the volume bound. Pass to a subsequence with fixed moving count and take \(L^p\) limits \(v_a\) of normalized pieces by Rellich, with piece norms converging to \(m_a\). The limits are mutually disjoint almost everywhere, have unit norms and satisfy \(u=\sum m_a v_a\). If \(m_a=0\), disjointness puts \(v_a\) on the limiting null zero set, impossible. In an old domain \(m_a v_a/u\) locally belongs to \(W^{1,p}\) (truncate the numerator where necessary, since it takes only the values \(0,u\)). It is zero or one, hence has zero gradient and is constant on this connected domain. This proves the limiting assignment, convergence in measure of the groups and \(L^p\) convergence of their pieces.

For the entire sequence assign each \(D_i\) by maximal overlap weighted by \(|u|^p\); along every extracted convergent subsequence the winning fraction tends to one. A strong \(W^{1,p}\) convergence assumption gives convergence of pieces also in that norm by the gradient restriction formula. Under \(L^p\) convergence the relevant local conclusion is the following quantitative measure estimate.

For fixed connected smooth \(K\Subset D_i\), with \(e_j=\|u_j-u\|_p\),
\[
 |K\setminus E_{j,a_j(i)}|\le C_K(e_j^p+e_j^{(p-1)n/(n-1)}).
\]
Delete the set \(|u_j/u-1|\ge1/4\), of volume \(O(e_j^p)\). The truncation to \([0,1]\) of \(2h_{j,a}/u-1/2\) agrees with the piece indicator on the remainder and has \(L^p\)-bounded gradient, supported on the deleted set. Its \(L^1\) gradient is \(O(e_j^{p-1})\), so Sobolev--Poincar\'e bounds its \(L^{n/(n-1)}\) distance from its mean by the same quantity. The winning mean eventually exceeds \(1/2\), giving the estimate.

\begin{proposition}[Mosco and norm-resolvent convergence]\label{prop:mosco}
Under the preceding assumptions, suppose additionally, relative to the fixed density, that
\[
 -\operatorname{div} A_j(x,\nabla u_j)=b_j(x)|u_j|^{p-2}u_j,\quad
 A_j(x,\xi)\cdot\xi\ge c|\xi|^p,\quad |A_j(x,\xi)|\le C|\xi|^{p-1},\quad |b_j|\le C .
\]
For any subunion \(F_j\) of moving domains, restrict to a subsequence for which the assigned old union \(D\) is fixed. Then \(W^{1,p}_0(F_j)\) converges to \(W^{1,p}_0(D)\) in the Mosco sense with respect to \(W^{1,p}\) on the ambient manifold. The minimizers of \(\|v\|_{W^{1,p}}^p/p-\int fv\) on these spaces converge strongly in \(W^{1,p}\), uniformly over \(\|f\|_{p'}\le1\). For \(p=2\), symmetric uniformly elliptic quadratic forms and mass densities uniformly bounded above and below by positive constants, with coefficients and densities converging in \(L^\infty\) have norm-convergent shifted resolvents after density conjugation to a fixed ambient \(L^2\) and zero extension.
\end{proposition}
\begin{proof}
Testing the equation gives the piece energy bounds. Because their supports are disjoint and the gradient vanishes on the zero set, \(\|\nabla u_j\|_p\le L\|u_j\|_p\); hence \(u_j\) is bounded in \(W^{1,p}\) and converges weakly there. To establish the internal zero trace for the Mosco lower condition, first obtain a logarithmic-gradient bound. For \(v\in C_c^\infty(F_j)\) use the test \(|v|^p u_j/|u_j|^p\), which has compact support in \(F_j\) and belongs to \(W^{1,p}\) by continuity and the nonvanishing of \(u_j\) on the support. For \(X=\|v\nabla u_j/u_j\|_p\) this gives \((p-1)c X^p\le pC X^{p-1}\|\nabla v\|_p+C\|v\|_p^p\); density extends the estimate. Given \(v_j\rightharpoonup v\) in \(W^{1,p}\), with these boundary conditions, \(v=0\) almost everywhere off \(D\) by compactness and convergence in measure of the domains.
Truncate \(v_j\) to \([-M_0,M_0]\), obtaining \(w_j\) and its limit \(w\). Along a subsequence, Rellich compactness and the strong \(L^p\) convergence of \(u_j\) yield almost-everywhere convergence of \(w_j,u_j\). Extending each quotient by zero on the zero set, extract a weak limit \(g\) in \(L^p\) of \(w_j\nabla u_j/u_j\) using the logarithmic-gradient bound. The identity
\[
 \frac{u_j}{1+|u_j|}\left(w_j\frac{\nabla u_j}{u_j}\right)
   =\frac{w_j}{1+|u_j|}\nabla u_j
\]
holds almost everywhere. Both coefficients are uniformly bounded and converge pointwise almost everywhere. For every \(L^{p'}\) test vector their products with the test converge strongly in \(L^{p'}\) by dominated convergence. Together with \(\nabla u_j\rightharpoonup\nabla u\), this gives \(ug/(1+|u|)=w\nabla u/(1+|u|)\). Thus \(g=w\nabla u/u\) on \(\{u\ne0\}\).

Cut off \(w\) where \(|u|<\varepsilon\), completing the transition at \(2\varepsilon\). The extra gradient is bounded by \(C|w\nabla u/u|\mathbf{1}_{0<|u|<2\varepsilon}\), tending to zero in \(L^p\). The cut-off function is supported away from the limiting zero set and is zero off \(D\); approximating it by interior smooth tests gives membership in \(W^{1,p}_0(D)\). Sending \(\varepsilon\downarrow0\) and then \(M_0\to\infty\) yields \(w\) and finally \(v\) in that space.

For recovery take \(\psi\) compactly supported in an assigned positive \(D_i\), with \(u>2\eta_0>0\) nearby. Testing by \(\eta^p\min(u_j-\eta_0,0)\) for a nonnegative local cutoff equal to one on the support gives \(\int_{\{u_j<\eta_0\}}\eta^p|\nabla u_j|^p=o(1)\): the negative truncation tends to zero in \(L^p\), so the cutoff and right-hand terms vanish. Multiply \(\psi\) by \(h_{j,a_j(i)}/\eta_0\) clipped to \([0,1]\). This gives strong recovery by the last estimate and convergence of the piece. For negative domains apply the same argument to \(-u_j\) with flux \(-A_j(x,-\xi)\), which satisfies the same coercivity and growth bounds. Finite sums of compactly supported tests in the old components and density give strong recovery on \(D\).

As a consequence, minimizers of \(\|v\|_{W^{1,p}}^p/p-\int fv\) converge strongly uniformly for \(\|f\|_{p'}\le1\): extract weakly convergent right sides, use Rellich for the pairings and Mosco convergence for the minima, then use strict and uniform convexity. For the asserted quadratic forms and densities, add a fixed coercive shift. The same argument gives norm-resolvent convergence in a fixed \(L^2\) after density conjugation and zero extension. Isolated projections and each eigenvalue converge; closed-manifold min--max lower bounds \(c\lambda_\ell(-\Delta_M)-C\) dominate each fixed positive-time heat trace.
\end{proof}

\noindent\emph{Completion of the proof of Theorem~\ref{first}.} For the original Schr\"odinger operators the identity
\[
 \cE_j(v)=\int (|\nabla v|^2+(V_j-\lambda_j)v^2)\,dV_j
         =\int u_j^2|\nabla(v/u_j)|^2\,dV_j
\]
holds on each such union. Test initially by \(v^2/u_j\) and extend by the logarithmic-gradient estimate. The zero modes are precisely the multiples of \(u_j\) on each component. The limiting ground eigenspace on \(D\) consequently has dimension equal to the number of its old components. Norm-resolvent convergence identifies the near-ground spectral projection and leaves a strictly positive next gap. There are finitely many old subunions, proving the final assertion of Theorem~\ref{first} even for changing assignments.
\section{Isolated conical zeros}\label{sec:cones}
\begin{proposition}[Upper gap bound at isolated conical zeros]\label{prop:upper}
Assume now that \(u=P_p+O(|x|^{m_p+1})\) at each of its finitely many singular zeros in normal coordinates, with the corresponding first derivative estimate, \(P_p\) homogeneous harmonic of degree \(m_p\ge2\) and its restriction to the unit sphere transverse to zero. Set \(\delta=\|u_j-u\|_\infty\). If \(E\) merges \(r\) old domains, then
\[
 0\le\lambda_r^D(H_j,E)-\lambda_j\le C\sum_p\delta^{\,2+(n-2)/m_p}.
\]
Moreover for \(0<\delta<1/2\) the volume of the symmetric difference from its assigned old union is
\[
 O\left(\delta+\sum_{m_p=n}\delta|\log\delta|
             +\sum_{m_p>n}\delta^{n/m_p}\right).
\]
\end{proposition}
\begin{proof}
Remove balls of radii \(R_p=L_0\delta^{1/m_p}\) for a large fixed \(L_0\). Choose \(\rho_*>0\) small so that the outer balls about the singularities are disjoint and the conical expansions hold there. In \(R_p\le\rho\le\rho_*\), \(\rho^{-m_p}(u(\rho\theta)+s)\) differs from \(P_p\) in spherical \(C^1\) by \(O(\rho_*+L_0^{-m_p})\) for \(|s|\le2\delta\). In a normal collar the implicit zero graph can be straightened continuously in \(\rho,s\); outside these balls the remaining compact regular zero hypersurface is transported by a gradient lift of the interpolation, tangential to the boundary spheres. In the unperturbed conical collars each old sign component meets a small sphere in one connected angular region per local end. Path excursions into an inner ball can therefore be replaced by paths in that end's outer collar, without changing connectivity between old labels. Thus for either sign the enlarged old sign set \(\{\pm u>-2\delta\}\) outside the balls has the old labels. A moving positive domain there is contained in the enlarged positive set.

Take \(u_j\) on its part with each chosen label, times a common cutoff vanishing near the balls, one outside \(2R_p\), and of derivative \(O(R_p^{-1})\). The pieces are Dirichlet tests by magnitude truncation, have pairwise disjoint supports in the form sense, and carry uniformly positive mass in their respective old cores. The ground-state identity bounds each energy by \(C\sum R_p^{-2}\int_{R_p\le|x|\le2R_p}u_j^2\le C'\sum R_p^{2m_p+n-2}\). Min--max gives the estimate. If there is no singularity, or \(\delta=0\), no labels merge.

The symmetric difference from the assigned old union lies in the balls and the band \(|u|\le2\delta\): away from the balls each point of the smaller old sign set connects to its core there. Normal collars at radius \(\rho\) occupy at most \(C\delta\rho^{-m_p}\) angular fraction. Integration gives the asserted bound: the radial integral is bounded by a constant times \(\delta\int_{R_p}^{\rho_*}\rho^{n-1-m_p}\,d\rho\), plus \(O(R_p^n)\) from each inner ball and \(O(\delta)\) on the remaining regular region.
\end{proof}
\section{Multiscale weighted-graph asymptotics for opening gaps}\label{sec:graph}
Assume in addition that at every exceptional point there is \(r_{pj}\to0\) such that \(r_{pj}^{-m_p}u_j(r_{pj}y)\to Q_p(y)\) in \(C^{m_p}_{\mathrm{loc}}(\mathbb R^n)\), and zero is a regular value of \(Q_p\). Taylor expansion and the rescaled equation give a harmonic polynomial with leading part \(P_p\). For a differentiable perturbation \(u_t=u+t v+o(t)\) in smooth norms, \(v(p)\ne0\) at each singularity suffices on a one-sided sequence: use \(r=t^{1/m_p}\), so \(Q_p=P_p+v(p)\); Euler's identity and spherical transversality ensure regularity.

For a sign component \(G\) of \(\{Q\ne0\}\), each end at infinity corresponds to an angular component of \(\{P\ne0\}\), by the same normal-collar construction. There are no bounded components, by the maximum principle. For constants \(b_e\) on its ends define
\[
 \mathcal C_G(b)=\inf_f\int_G Q^2|\nabla f|^2,
\]
over bounded smooth tests smooth to the lateral boundary on bounded sets, equal to the indicated constants at sufficiently distant ends.

\begin{lemma}[Weighted capacity of a model component]\label{lem:capacity}
The functional \(\mathcal C_G\) is a quadratic form with kernel precisely the constants and representation \(\sum_{e<e'}\gamma_{ee'}(b_e-b_{e'})^2\), with strictly positive \(\gamma_{ee'}\).
\end{lemma}
\begin{proof}
Use end coordinates \(y=\rho\Psi_\rho(\theta)\) straightening the angular zero graphs. There are bounded angular Jacobians in both directions and bounded \(\rho\partial_\rho\Psi_\rho\), and \(Q^2\asymp \rho^{2m}P(\theta)^2\). With \(d_p=2m+n-2\), radial Cauchy--Schwarz gives existence of a ray limit for finite-energy functions almost everywhere; for a prescribed constant trace it gives
\[
 \int_{\Omega_e}|P|^2|f(R\Psi_R(\theta))-b_e|^2d\theta
 \le CR^{-d_p}\int_{G\cap\{|y|>R\}}Q^2|\nabla f|^2,
\]
since \(\int_R^\infty\rho^{-d_p-1}d\rho=R^{-d_p}/d_p\). Hence bounded finite-energy tests with these traces give the same infimum: truncate between the extreme end values, make constant through \(R<|y|<2R\) at energy cost bounded by the vanishing tail energy, then cut off the difference from a smooth background at distance \(\varepsilon\) from the side. The additional cutoff energy is \(O(\varepsilon)\): on bounded side collars \(|Q|\le C\varepsilon\), the cutoff gradient is \(O(\varepsilon^{-1})\), the function difference bounded, and the collar volume \(O(\varepsilon)\).

Exhaustion, local weak \(H^1\) compactness and the trace bound (first with total energy) give a minimizer. It is unique by strict convexity modulo constants and the assigned traces. Orthogonality against zero-trace variations shows linearity in \(b\); zero energy forces a common value on all ends.

For boundary data \(+1,-1,0,\ldots,0\) on two chosen ends and the others, taking absolute value strictly lowers the minimum: the original interior solution changes sign and hence vanishes somewhere, while a nonzero nonnegative minimizing solution cannot vanish in the interior by the strong minimum principle. Thus each off-diagonal matrix entry is strictly negative, and zero row sums give the edge representation.
\end{proof}

Use one vertex for each \(D_i\), with \(B(c)=\sum_i c_i^2\int_{D_i}u^2\,dV_0\). Let \(i(e)\) be the old angular label of a model end and define
\[
 \mathcal A_p(c)=\sum_{G\subset\{Q_p\ne0\}}\mathcal C_G((c_{i(e)})_e),\qquad
 \mathcal A_j(c)=\sum_p r_{pj}^{\,2m_p+n-2}\mathcal A_p(c).
\]
Here the sum over \(G\) means its connected components. End labels may repeat. Let \(k\) be the old count and \(\beta_0\) the number of connected components of the union of the resulting finite graphs.
\begin{theorem}\label{thm:graph}
There are eventually precisely \(\beta_0\) moving domains, one for each graph component. Write \(\mu_{\ell j}\) for the ordered eigenvalues of \((\mathcal A_j,B)\) and \(\lambda_{\ell j}^D\) for the Dirichlet spectrum on the nonzero set. Then the first \(\beta_0\) terms equal \(\lambda_j\) and
\[
 \frac{\lambda_{\ell j}^D-\lambda_j}{\mu_{\ell j}}\longrightarrow1
 \quad(\beta_0<\ell\le k),\qquad
 \liminf_j(\lambda_{k+1,j}^D-\lambda_j)>0.
\]
The same assertions hold component by component.
\end{theorem}
\begin{proof}
\noindent\emph{Step 1: Component identification.} Write \(r=r_{pj},m=m_p,d_p=2m+n-2\) for each point in turn. For \(Rr\le\rho\le\rho_*\), where \(\rho_*\) is fixed sufficiently small, the spherical \(C^1\) error between \(\rho^{-m}u_j(\rho\cdot)\) and \(P\) is \(O(\rho_*+1/R)+o(1)\). Indeed the lower Taylor coefficients of degree \(h<m\) are \(O(r^{m-h})\), by the assumed full blow-up at the origin. The same expansion bounds the logarithmic radial derivative. The end charts then have uniform metric distortion and \(u_j^2\asymp \rho^{2m}|P|^2\) there, with the charts on each fixed rescaled annulus tending to the model charts. On a fixed large rescaled inner ball the regular zero surface and its intersection with the outer sphere are transverse. Lift their interpolation by a boundary-tangent vector field to obtain diffeomorphisms converging to the identity in \(C^1\). The outer fixed region also has stable signs and connections. The intermediate product annuli attach precisely the named ends. This proves the component identification.

\noindent\emph{Step 2: Local lower bounds.} Any bounded-mass sequence of Dirichlet tests with shifted energy \(o(1)\) converges, along a subsequence in \(L^2\), to \(\sum c_i u\mathbf{1}_{D_i}\), by the compactness and null-form characterization above. For sequences with \(\cE_j=O(r^{d_p})\), let \(f_j=v_j/u_j\). On the fixed outer anchoring annulus \(\rho_*/2\le\rho\le\rho_*\) on each end, the signed \(L^2\) convergence supplies a radius \(\rho_{0j}\) with angular squared error from \(c_{i(e)}\), weighted by \(P^2\), equal to \(o(1)\). Use radial Cauchy--Schwarz in the end charts from \(\rho_{0j}\) down to \(rs\), where \(R\le s\le\rho_*/(2r)\). The integral of the reciprocal radial energy weight is bounded by \(C\int_{rs}^{\rho_{0j}}\rho^{-d_p-1}\,d\rho\le C(rs)^{-d_p}\). Consequently the angular squared error is at most
\[
 o(1)+Cs^{-d_p}(r^{-d_p}\cE_j).
\]
All these radii lie in the end coordinate collar; the comparison constants are independent of \(j,s\) for fixed \(\rho_*\).

On inner compact subsets of \(G\), \(\nabla_y[f_j(ry)]\) is bounded in \(L^2\); the end estimate bounds its constant mode on one interior annulus patch, and a chain of overlapping balls propagates that bound. Local weak compactness gives a limiting \(f_G\); the rescaled energy bound and exhaustion by compact subsets give finite weighted energy on \(G\). Passing first on compact angular subsets and then by Fatou, the radial estimate bounds its difference from the assigned constant by \(Cs^{-d_p}\) in weighted squared norm, so its ray trace equals that constant, since finite energy gives a ray limit almost everywhere and Fatou applied as \(s\to\infty\) identifies that limit with the prescribed value. Clip each \(f_G\) between the smallest and largest prescribed end constants. This preserves the ray traces and does not increase its energy. Lemma~\ref{lem:capacity}, lower semicontinuity on inner compact sets and exhaustion therefore yield
\[
 \liminf_j r^{-d_p}\int_{B(p,\rho_*)}u_j^2|\nabla(v_j/u_j)|^2\,dV_j\ge \mathcal A_p(c).
\]
In particular \(o(r^{d_p})\) total energy forces \(c\in\ker \mathcal A_p\).

\noindent\emph{Step 3: Recovery maps.} Prescribe \(v_j=c_i u_j\) on the exterior and annular labels. On each model use a linear family of smooth near-minimizers constant at each distant end, transplant through the inner diffeomorphism, and multiply by \(u_j\). Choose exact constants on the kernel and approximate a basis of minimizing gradients on a complement in energy norm. For any fixed tolerance the finite family of tests is fixed before letting \(j\to\infty\); the tolerance is then sent to zero in the min--max upper bound. Hence the masses tend to \(B\), the local energy divided by \(r^{d_p}\) approximates \(\mathcal A_p\) uniformly on the coefficient unit sphere, and on its kernel the local energy is exactly zero. The joins have identical traces on whole end collars.

\noindent\emph{Step 4: Multiscale kernel restriction.} From any subsequence extract convergent ratios in \([0,\infty]\) amongst all finitely many scales \(s_{pj}=r_{pj}^{2m_p+n-2}\). At a given scale \(t_j\) let \(\mathcal H=\bigcap_{s_{pj}/t_j\to\infty}\ker \mathcal A_p\); on \(\mathcal H\) sum the same-scale forms with their positive limiting ratios as coefficients, obtaining \(\mathcal A_*\). Min--max with the preceding recovery maps on \(\mathcal H\) bounds each scaled eigenvalue from above by the corresponding eigenvalue of \((\mathcal A_*,B)|_{\mathcal H}\); stronger-scale terms vanish exactly.

For a bounded lower-limit eigenvalue of index \(\ell\), extract the first \(\ell\) orthonormal eigenfunctions. Their limits give \(\ell\) \(B\)-orthonormal vectors in \(\mathcal H\), so \(\ell\le\dim\mathcal H\). Apply the local lower bound on disjoint balls to each linear combination on this subspace; the maximal limiting quotient is at most the scaled lower limit. This proves convergence at the scale, including vanishing terms; higher indices diverge. The identical finite-dimensional argument for \(\mathcal A_j\) gives the same limits. Restricting from one scale to the kernel of its form passes to the next: every index \(\beta_0<\ell\le k\) has exactly one positive finite limit in this list. Comparing at its active scale proves the ratio assertion in Theorem~\ref{thm:graph}, including arbitrarily separated neck scales. The fixed next gap and the \(\beta_0\) exact eigenvalues follow from Theorem~\ref{first} and the ground-state formula.
\end{proof}

\section{Sharpness on the fixed sphere}\label{sec:sphere}
\begin{proposition}[Sharpness and the quadratic coefficient]\label{prop:sharp}
For each \(n\ge3\) and each degree \(m\ge2\) there is a smooth eigenfunction deformation \(u_t\) on the fixed sphere \(S^n\), with fixed eigenvalue \(m(m+n-1)\), for which positive opening gaps have order \(t^{2+(n-2)/m}\) as \(t\downarrow0\). In degree two we may take
\[
 u_t=P(x)+tZ(x,z),\quad
 P=x_1^2-\frac{\sum_{i=2}^n x_i^2}{n-1},\quad Z=z^2-\frac{|x|^2}{n}.
\]
The positive domain is connected for small \(t>0\), and its second Dirichlet eigenvalue minus \(2(n+1)\) is asymptotic to
\[
 \frac{8n^{n/2-1}}{S_{n-1}S_{n+3}}\,t^{(n+2)/2},
 \qquad S_l=\int_0^\pi\sin^l\alpha\,d\alpha .
\]
\end{proposition}
\begin{proof}
\noindent\emph{General degree.}
Use coordinates \((x,z)\in\mathbb R^n\times\mathbb R\) on \(S^n\). Take a degree \(m\ge2\) homogeneous harmonic \(P(x)\) zonal around \(x_1\), with \(P(e_1)>0\), and \(Z\) a degree-\(m\) spherical harmonic zonal around the \(z\) axis, normalized to one at the north pole. Then \(u_t=P(x)+tZ\) has fixed eigenvalue \(m(m+n-1)\). The restriction of \(P\) to \(S^{n-1}\) is the degree-\(m\) orthogonal polynomial in \(x_1\) for weight \((1-x_1^2)^{(n-3)/2}\); all roots are simple and interior, since the product of the interior sign-changing factors would otherwise contradict orthogonality to lower degrees. The \(m+1\) angular bands are connected and the only singular zeros are the poles. At scale \(t^{1/m}\) the two models are \(P+1\) and \(P+(-1)^m\). For \(P+\sigma\) all ends with sign \(\sigma\) connect radially to zero, while opposite ends remain over their separate angular bands. For even \(m\) the alternating angular bands have at least two positive bands (both outer bands are positive by the chosen normalization), which merge at the poles. For odd \(m\ge3\) each sign has at least two bands, giving mergers as well. Theorem~\ref{thm:graph} gives strictly positive coefficients at order \(t^{2+(n-2)/m}\), proving sharpness for each \(m,n\).

\noindent\emph{Degree two.} Take \(P,Z\) as in the statement. The positive domain is connected by the pole mergers. We compute its first opening gap. On \(Q=P+1>0\), write \(x_1=sh,\ (x_2,\dots,x_n)=\sqrt{s^2+n}\sqrt{1-h^2}\,\omega\), \(s\in\mathbb R,\ n^{-1/2}<h<1,\ \omega\in S^{n-2}\). These orthogonal meridian coordinates cover \(Q>0\) off the axis: at fixed \(x_1\), the transverse radius squared \((x_1^2/h^2+n)(1-h^2)\) decreases strictly from \((n-1)(x_1^2+1)\) to zero as \(h\) increases from \(1/\sqrt n\) to one, exactly the interval specified by \(P+1>0\). Direct substitution gives \(Q=(s^2+1)(nh^2-1)/(n-1)\). If \(R=\sqrt{s^2+n}\sqrt{1-h^2}\), the Euclidean line element is \(dx_1^2+dR^2+R^2g_{S^{n-2}}\). Using \(x_1=sh\), the mixed meridian term cancels and
\[
 g_{ss}=\frac{s^2+nh^2}{s^2+n},\qquad
 g_{hh}=\frac{s^2+nh^2}{1-h^2}.
\]
Hence \(g^{ss}\sqrt{\det g}=\sqrt{g_{hh}/g_{ss}}R^{n-2}\) against standard angular measure, and \(Q^2g^{ss}\sqrt{\det g}=a_s(s)b_h(h)\), where
\[
 a_s(s)=(s^2+1)^2(s^2+n)^{(n-1)/2},\quad b_h(h)=((nh^2-1)/(n-1))^2(1-h^2)^{(n-3)/2}.
\]
Let
\[
 J=\int_{\mathbb R}a_s(s)^{-1}\,ds,\qquad
 I_h=|S^{n-2}|\int_{1/\sqrt n}^1 b_h(h)\,dh.
\]
The unit-jump conductance is \(I_h/J\): drop the nonnegative angular energy and use Cauchy--Schwarz on each line; truncated normalized integrals of \(a_s^{-1}\) give smooth profiles depending only on \(s\), constant at both ends, whose energies approach this bound. The profiles extend smoothly across the axis locally: \(s=x_1/h\), and the nonzero derivative in the radius relation at \(h=1\) yields smooth \(h\) as a function of \((x_1,R^2)\). Smooth cutoff approximations of the truncated integral preserve the end constants and converge in the one-dimensional energy. Each old positive domain has mass \(I_h S_{n+3}\) by latitude integration. The two identical pole edges in parallel therefore give the eigenvalue \(4/(JS_{n+3})\).

Substitute \(q=s/\sqrt{s^2+n}\) to obtain \(J=n^{1-n/2}\int_{-1}^1 (1-q^2)^{n/2}/(1+(n-1)q^2)^2\,dq\). Subtracting the derivative of \(q(1-q^2)^{n/2}/(1+(n-1)q^2)\) from twice the integrand leaves \((1-q^2)^{n/2-1}\), proving \(J=n^{1-n/2}S_{n-1}/2\). This proves Proposition~\ref{prop:sharp}.
\end{proof}
\begin{remark}
The explicit degree-two coefficient uses the parameter \(t\) in \(u_t=P+tZ\). The graph theorem concerns regular zero levels of the entire rescaled polynomials; extending its mechanism to blow-ups with residual singular zeros would require a further analysis of the connections at those zeros.
\end{remark}

\section*{Declaration of AI assistance}
OpenAI's ChatGPT and Codex were used extensively in the mathematical exploration, development of proofs, computational checks, literature review, and preparation of this manuscript. The authors directed the research and selected the results presented in this work. The authors take full responsibility for the mathematical claims and the final manuscript.

\end{document}